\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Unit congruences in a totally real field},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Unit congruences in a totally real field}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct an infinite totally real field in whose ring of
integers a unit congruence with rational data is soluble exactly
when the order of a residue class has its prime factors in a
prescribed computably enumerable set.
A polynomial with specified norm and a fresh totally ramified
prime realises each allowed class while keeping field membership
decidable.
This gives undecidable equations in two, three and four unknowns,
with the same prime inputs working in finite extensions after
an effective adjustment.
Separately, a sparse localisation makes the norm obstruction
sufficient over every algebraic field, even for intermediate
rings with that fraction field.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Can a unit be congruent to five modulo a given prime?
Over \(\Z\) the only candidates are \(1,-1\).
Over the integers of a fixed number field one can compute a
finite generating set of units and reduce it modulo the prime.
We construct a decidable infinite field where this last
question has any prescribed computably enumerable degree of
unsolvability. We also determine the precise role of the
degree of the field in a different construction with a
fixed set of allowed denominators.

\subsection{Background}
Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} established the Diophantine
representation theorem over the integers. The preprint
of Sun and Xie~\cite[Theorem~1.1]{SX} gives representations
with four nonnegative or five unrestricted integer unknowns.
Our principal examples use algebraic integers.
They give no reduction of those variable counts over \(\Z\).
Poonen~\cite{Poonen03} used elliptic curves to study large
subrings of \(\Q\), and Poonen and Shlapentokh~\cite{PS35}
developed Diophantine models over large subrings of number
fields. In a different direction Ganz~\cite[Theorem~5.2(3)]{Ganz103}
studies low-variable problems over a computable algebraic
field with a decidable root set. We study a single equation
with an integral unit condition. The first construction needs
no primes inverted. The second uses ray classes to arrange
one support for all algebraic extensions.

\subsection{The two constructions}

\begin{definition}
For \(m\ge1,\ b\in\Z\), the five tests ask for points over
one given ring on the following hypersurfaces, taking
\(\delta=0,1\) in the last two lines and omitting \(U\)
at \(\delta=0\):
\[
 \begin{aligned}
       C_{m,b}\colon\quad p(b+mZ)&=1,\\
       p(b+m(Z(1+Y)+\delta U^2))&=1,\\
       (p(b+mZ)-1)^2&=m^2p(p^3-x^3+\delta p U^2).
 \end{aligned}
\]
A \(P\)-number is a positive integer with prime factors in
\(P\). Given a set \(S\) of primes, remove from \(m\) the
prime powers supported on \(S\), leaving \(M\). If
\((b,M)=1\), let \(o_S(m,b)\) be the order of \(b\) in
\((\Z/M\Z)^\times\) modulo the subgroup generated by \(-1\)
and \(S\), with order one for \(M=1\).
\end{definition}
The norm tests this order in every finite layer.
Figure~\ref{fig:unit142} shows how to obtain the converse.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=huge,row sep=large]
 b^d\equiv t\bmod M
 \arrow[r,"{\text{choose } f}"] &
 M^d f(-b/M)=(-1)^d t \arrow[d,"{f(z)=0}"]\\
 p(b+mZ)=1 &
 N_{\Q(z)/\Q}(b+Mz)=t
 \arrow[l,"{t\ \text{invertible}}"']
\end{tikzcd}
\caption{For odd \(d\ge3\), the freedom to add a multiple of
\(b+MX\) makes \(f\) totally real and Eisenstein after translation
without changing the value that determines the norm.}
\label{fig:unit142}
\end{figure}
\begin{restated}{th:units142}
For every computably enumerable set \(P\) of odd primes containing
three, there is an infinite totally real field \(L\) with the
following properties.
\begin{enumerate}
\item Every finite subfield has degree a \(P\)-number, and
every \(P\)-number occurs. For each number field \(F\), the
field \(FL\) is decidable in a fixed effective algebraic closure
of \(\Q\) and has effective Northcott, uniformly in \(F\).
This means for each rational bound one can list all elements up to that bound in absolute
multiplicative Weil height.
\item For all sets \(S\) of rational primes, \(m\ge1\) and
\(b\in\Z\), one has
\[
 C_{m,b}(\mathcal O_L[S^{-1}])\ne\varnothing
 \quad\Longleftrightarrow\quad
 (b,M)=1\ \text{and}\ o_S(m,b)\ \text{is a \(P\)-number}.
\]
\item For each fixed finite \(S\), this decision problem on
pairs \(m,b\) is truth-table equivalent to \(P\).
\end{enumerate}
\end{restated}

For instance \(5^3\equiv1\bmod31\), whereas
\(5^2\equiv-1\bmod13\). With no primes inverted the first
input is always positive and the second always negative,
since \(3\in P\) and \(2\notin P\).

We next choose \(P\) to obtain a common reduction. Every
coded input has rational points and integral points at every
finite place. The cubics remain smooth over \(\Z\).
\begin{restated}{th:stable142}
Let \(W\subseteq\mathbb N\) be computably enumerable and
\(g\colon\mathbb N\to\mathbb N\) computable, nondecreasing
and unbounded. There exist a field \(L\) as in
Theorem~\ref{th:units142}, an infinite recursive set
\(\Sigma\) of rational primes with
\[
  \#\{s\in\Sigma:s\le X\}\le g(\lfloor X\rfloor),\qquad
                \sum_{s\in\Sigma}s^{-\epsilon}<\infty
                          \quad(\epsilon>0),
\]
and two computable arrays of prime pairs \((m,b)\) indexed
by \(e,j\ge0\). In the first array \(b=5\), and in the
second \(b>j\). In both \(m>b+1\), \(m\notin\Sigma\).
The arrays and \(\Sigma\) may be chosen independently of \(W\).

For every number field \(F\), positive integer \(c\), finite
set \(T\) of rational primes, and every ring
\[
    \Z+c\mathcal O_L\ \subseteq A\subseteq\
                 \mathcal O_{FL}[(\Sigma\cup T)^{-1}],
\]
take \(j\ge\max(\{[F:\Q]\}\cup T)\). Use the second
array, or either array if \(5\notin T\).
For each \(e\) and each of the five equations, solubility
over \(A\) is equivalent to \(e\in W\). For all five equations this is also equivalent to Zariski density
of \(A\)-points. None of the inputs has a point over \(\Z\).

On \(\mathcal O_L\) one may always use the first array with
\(j=1\). The five decision problems on arbitrary integer
pairs \(m\ge1,b\) over \(\mathcal O_L\) are truth-table
equivalent to \(W\).
\end{restated}

Here \(c\) may be divisible by the input prime. Even then
the power of that prime in the conductor adds no new forbidden
prime divisor to the relevant order. Corollary~\ref{cor:genus142}
also gives three-variable examples over the same ring with
unbounded geometric genus of the curve factor.

For the second construction write \(k\mid[E:\Q]_{\rm st}\)
if a finite subfield of \(E\) has degree divisible by \(k\).
\begin{restated}{th:ray142}
Let \(W\subseteq\mathbb N\) be computably enumerable, let
\((k_i)_{i\ge0}\) be any computable sequence of integers
at least two and let \(g\) be as in Theorem~\ref{th:stable142}.
There are a recursive set \(\Lambda\) of rational primes
with the two bounds of that theorem and a computable increasing
sequence of primes \(l_i>37\) outside \(\Lambda\).
For every algebraic extension \(E/\Q\), every ring
\[
       \Z[\Lambda^{-1}]\subseteq A
                    \subseteq\mathcal O_E[\Lambda^{-1}],
       \qquad \operatorname{Frac}(A)=E ,
\]
and every \(i\), each of the five equations with \(m=l_i,b=5\)
is soluble over \(A\) exactly when
\[
                  i\in W\qquad\text{or}\qquad k_i\mid[E:\Q]_{\rm st}.
\]
For the conic and the cubics this is again equivalent to
Zariski density. In particular, at a negative index every
number field of degree divisible by \(k_i\) supplies solutions
over its localised ring of integers, and no other number
field does.
\end{restated}

Taking \(k_i=(i+2)!\) makes the selected inputs agree with
\(W\) from some index onwards for each field missing a finite
divisor. The cutoff can depend on the field.

\section[Units in a totally real field]{Realising all admissible unit congruences}
\label{sec:units142}

For integers \(m\ge1,b\) and a ring \(A\) in an algebraic
extension of \(\Q\), write \(C_{m,b}(A)\) for the solutions of
\[
                        p(b+mZ)=1 .
\]
A unit in the prescribed residue class has a rational norm.
We construct a field in which this necessary condition suffices
simultaneously for every rational residue class and every choice
of rational primes to invert.

Let \(P\) be a computably enumerable set of odd primes containing
three. Call a positive integer a \(P\)-number if all its prime
divisors belong to \(P\), allowing one. For a set \(S\) of
rational primes let \(M\) be the part of \(m\) prime to \(S\),
obtained by removing all powers of primes in \(S\).
When \((b,M)=1\), let \(o_S(m,b)\) be the order of the image
of \(b\) in
\[
         (\Z/M\Z)^\times/\langle-1,\ s\bmod M\ (s\in S)\rangle ,
\]
with order one at \(M=1\). No effectiveness assumption on \(S\)
is needed for this definition.

\begin{lemma}\label{lem:real142}
Suppose \(d\ge3\) is odd, \(t\ne0\), \((b,m)=1\) and
\(b^d\equiv t\bmod m\). Given a number field \(K\) and an
arbitrarily large lower bound, one can effectively find a
rational prime \(r\) above the bound, unramified in \(K\),
and a totally real algebraic integer \(z\) such that
\[
 [K(z):K]=[\Q(z):\Q]=d,\qquad
 N_{\Q(z)/\Q}(b+mz)=t .
\]
Every prime of \(K\) over \(r\) is totally ramified in \(K(z)\).
\end{lemma}
\begin{proof}
For a monic polynomial \(f\) of degree \(d\) prescribe
\(m^d f(-b/m)=(-1)^d t\). The leading monomial contributes
\((-b)^d\). The other contributions have coefficients
\(m^{d-j}(-b)^j\), \(0\le j<d\), of gcd \(m\). Thus a
monic integral \(f_0\) exists by the congruence. We may add
\((b+mX)g(X)\) for any integral \(g\) of degree at most \(d-2\).

Take \(r\nmid mt\) as in the statement with \(r\equiv-1\bmod d\),
using Dirichlet's theorem. Since \((d,r-1)=1\), there is
a \(u\in\Z\) with \((b+mu)^d\equiv t\bmod r\).
The polynomials \((X-u)^d\) and \(f_0\) agree at \(-b/m\)
modulo \(r\), so a choice of \(g\) gives \(f\equiv(X-u)^d\bmod r\).
Adding \(r(b+mX)\) if necessary makes \(r^2\nmid f(u)\).
Thus \(f(X+u)\) is Eisenstein at each prime over \(r\),
because \(r\) was unramified.

Finally add
\[
             N r^2(b+mX)\prod_{j=1}^{d-2}(X-a_j)
\]
with distinct integers \(a_j\ne-b/m\). For large positive
\(N\), division by \(N\) and comparison of signs around the
\(d-1\) simple real zeros of the added factor give at least
\(d-1\) real roots. The last is real as well. A search by real
root counting terminates. Eisenstein still applies, and the
prescribed value gives the norm for any root \(z\).
\end{proof}

\begin{theorem}\label{th:units142}
For every computably enumerable set \(P\) of odd primes containing
three, there is an infinite totally real field \(L\) with the
following properties.
\begin{enumerate}
\item Every finite subfield has degree a \(P\)-number, and
every \(P\)-number occurs. For each number field \(F\), the
field \(FL\) is decidable in a fixed effective algebraic closure
of \(\Q\) and has effective Northcott, uniformly in \(F\).
This means for each rational bound one can list all elements up to that bound in absolute
multiplicative Weil height.
\item For all sets \(S\) of rational primes, \(m\ge1\) and
\(b\in\Z\), one has
\[
 C_{m,b}(\mathcal O_L[S^{-1}])\ne\varnothing
 \quad\Longleftrightarrow\quad
 (b,M)=1\ \text{and}\ o_S(m,b)\ \text{is a \(P\)-number}.
\]
\item For each fixed finite \(S\), this decision problem on
pairs \(m,b\) is truth-table equivalent to \(P\).
\end{enumerate}
\end{theorem}
\begin{proof}
Enumerate all quadruples \((m,b,d,t)\) as in
Lemma~\ref{lem:real142} with \(d\) a \(P\)-number. This is
an infinite effective enumeration, since it includes \(d=3\)
and arbitrarily many \(t\). Begin with \(K_0=\Q\). At
step \(n\ge1\) apply the lemma over \(K_{n-1}\), put
\(D_n=d[K_{n-1}:\Q]\), and require
\[
                    r_n>(2n^2)^{n^2D_n^2}.
\]
Set \(K_n=K_{n-1}(z)\) and \(L=\bigcup_nK_n\). Every stage
is totally real of the required degree. The root fields
\(\Q(z)\) realise every admissible degree \(d\ge3\),
by using \(m=b=t=1\). Degree one is automatic.

Fix a number field \(F\) of degree \(f\). For all \(n\ge f\)
large enough that the displayed bound exceeds
\(|\operatorname{disc} F|\), the prime \(r_n\) is unramified
in \(FK_{n-1}\), by the local compositum property. Thus
every prime there over \(r_n\) remains totally ramified in
\(FK_n\). Write \(H\) for the absolute multiplicative height.
If \(\alpha\in FK_n\setminus FK_{n-1}\), take a distinct
conjugate \(\alpha'\) over \(FK_{n-1}\). At a chosen place
over \(r_n\) both embeddings induce the unique place of
\(FK_n\) over the restricted place. If \(\alpha\) is
nonintegral there, then \(H(\alpha)\ge r_n^{1/(fD_n)}\).
Otherwise \(\alpha,\alpha'\) have the same residue
because the residue extension is trivial. In the compositum
of the two conjugates of \(FK_n\), of degree at most
\((fD_n)^2\), the nonzero difference therefore satisfies
\[
 r_n^{1/(fD_n)^2}\le H((\alpha-\alpha')^{-1})
                      \le 2H(\alpha)^2.
\]
Both bounds imply \(H(\alpha)>n\). This proves an effective
cutoff for each requested height even in \(FL\). In the
last field before the cutoff one can enumerate primitive
minimal polynomials using the degree and height bounds and
test their roots for membership by number field arithmetic.
Indeed for degree \(a\) and height at most \(B\ge1\) the
absolute coefficients are at most \(2^a B^a\), by the
Mahler measure formula. Comparing algebraic heights and
filtering produces the desired list. Taking a height bound
for a given algebraic number decides membership. Integrality
is decidable from its primitive minimal polynomial.

Suppose \(p(b+mZ)=1\) over the indicated localisation.
The coordinates belong to \(\mathcal O_K[S^{-1}]\) for a
finite subfield \(K\) of degree \(d\). The norm of \(b+mZ\)
is a unit in \(\Z[S^{-1}]\) congruent to \(b^d\bmod M\),
by taking the determinant in an integral basis. Hence
\((b,M)=1\) and \(o_S(m,b)\mid d\).
Conversely choose a \(P\)-number \(d\ge3\) divisible by
the indicated order. We may multiply by three if necessary.
Then \(b^d\) modulo \(M\) is represented by a nonzero signed
integer \(t\) supported on \(S\), since inverses in a finite
group are positive powers. The enumeration includes
\((M,b,d,t)\). Its root \(z\) gives a unit \(b+Mz\)
in the localisation by the norm identity. Take
\(Z=z/(m/M)\) and \(p=(b+Mz)^{-1}\).

For finite \(S\), factoring the order gives the nonadaptive
queries to \(P\). For the reverse direction let \(q\) be
any odd prime. Find a prime \(m\notin S\) with
\(v_q(m-1)=1\) for which every \(s\in S\) is a \(q\)-th
power modulo \(m\). Here is a proof of existence, including
the case \(q\in S\). In \(B=\Q(\zeta_q)\) the class of
\(\zeta_q\) is independent of the classes of the \(s\)'s
modulo \(q\)-th powers. Valuations over \(s\) first force
its exponent to be divisible by \(q\), since the ramification
indices are one or \(q-1\). A nontrivial power of \(\zeta_q\)
has no \(q\)-th root in \(B\), by the degree of
\(\Q(\zeta_{q^2})\).
In the splitting field obtained by adjoining these radicals
the Galois group over \(B\) acts through a vector space of
exponents in \(\F_q\). It is the entire space, since an
annihilating vector would give a product of radicals fixed
over \(B\), contrary to independence. Take an automorphism
trivial on the radicals of \(S\) and nontrivial on
\(\zeta_{q^2}\). Chebotarev~\cite{LO126} applied over
\(\Q\) gives the required primes. The restrictions hold
throughout its conjugacy class. The conditions are testable
by a search. Choose \(b\) of order \(q\) modulo \(m\).
Its image in the quotient still has order \(q\), since all
the generators divided out have order prime to \(q\).
This is a single query for membership of \(q\) in \(P\).
Composite inputs and the prime two need no queries.
\end{proof}

\begin{example}\label{ex:real142}
With \(S=\varnothing\), \(m=31,\ b=5\), we have \(5^3=125
\equiv1\bmod31\) and order three modulo signs. The norm
condition is \(31^3 f(-5/31)=-1\). For instance,
\(f=X^3-11X^2-8X-1\) gives
\[
             -125-11\cdot25\cdot31+40\cdot31^2-31^3=-1 .
\]
Neither sign of one is a root, and the discriminant is \(2857>0\).
Thus a root in a totally real cubic field gives a unit \(5+31z\).
The tower uses the same norm prescription with additional
ramification. It need not contain this particular cubic field.
For comparison \(5^2\equiv-1\bmod13\), so the order modulo
signs is two. The same tower excludes the input \(m=13\).
\end{example}

\section[The same inputs in finite extensions]{Prime inputs that survive finite extensions}
\label{sec:stable142}

We now arrange that a single prime coefficient tests membership
in a given computably enumerable set. The obstruction must
persist if the field is enlarged or prime denominators are
allowed. Conversely the positive witness should already lie
in a prescribed subring of the algebraic integers.

For \(\delta\in\{0,1\}\) use the cubic
\[
              p\big(b+m(Z(1+Y)+\delta U^2)\big)=1 ,
\]
omitting \(U\) at \(\delta=0\). We also consider the quartics
\[
             \big(p(b+mZ)-1\big)^2
                      =m^2p(p^3-x^3+\delta p U^2)
\]
with the same convention. In referring to the five equations
we include the conic \(C_{m,b}\). Here \(b,m\) are coefficients.

\begin{lemma}\label{lem:five142}
Suppose \((b,m)=1,\ b>0\). All five hypersurfaces are
smooth and geometrically integral over \(\Q\), with all
variables essential. They have rational points and integral
points over every \(\Z_l\). The conic and cubics are smooth
over \(\Z\) with geometrically integral fibres. Neither
cubic is geometrically isomorphic over \(\Q\) to a product
of a one-dimensional torus with affine space.
Over any ring the conic and cubics have equivalent solubility.
Over an integrally closed domain of characteristic zero all
five tests agree, and any solution of the conic lifts to
all four other equations even without integral closedness.
These solubility implications hold for all integers \(b\) and \(m\ge1\).
\end{lemma}
\begin{proof}
Write \(G=b+m(Z(1+Y)+\delta U^2)\), using \(G=b+mZ\)
for the conic. Eliminating \(p\) gives the principal open
\(G\ne0\) in affine space and \(G\) remains a nonzero
polynomial over each residue field. Any constant directional
derivative killing \(pG-1\) first fixes \(p\), by considering
terms independent of \(p\), then fixes the other variables.
For the cubics \(G\) is irreducible over \(\overline\Q\)
by primitivity as a linear polynomial in \(Y\). Thus \(G\)
generates the group of units modulo constants on this open.
On a product as above every nonzero level set of a generator
is smooth, whereas the level \(G=b\) has a singularity
at \(Z=1+Y=0\) with \(U=0\) when present.

The conic lifts by \(Y=U=0\) or \(x=p,\ U=0\), and
one reads \(Z(1+Y)+\delta U^2\) from the cubic. Take
\(p=1/b,\ Z=0\) away from primes dividing \(b\)
and \(p=1,\ Z=(1-b)/m\) there.
In either quartic, reduction modulo \(p\) forces \(p\)
to be a unit. The fraction \((p(b+mZ)-1)/m\) has integral
square and lies in the domain if it is integrally closed.
Then \((p^{-1}-b)/m\) supplies the conic coordinate.
Over characteristic zero fields set \(t=x/p,\ u=U/p\)
and \(v=(p(b+mZ)-1)/(mp^2)\). The result is the product
of a torus with \(v^2=1-t^3+\delta u^2\), smooth and
geometrically integral by the gradient test and the
simple roots of \(1-t^3\) (use \(v-u,v+u\) for \(\delta=1\)).
A constant direction annihilating the defining polynomial
fixes \(p\) and \(Z\) by its \(Z^2\) and \(Z\) coefficients,
then \(x,U\) by the remaining terms.
\end{proof}

\begin{lemma}\label{lem:dense142}
The tower in Theorem~\ref{th:units142} can be chosen so that
for each \(P\)-number \(d\ge3\) and every \(c\ge1\), the curve
\(v^2=1-t^d\) has infinitely many points over
\(\Z+c\mathcal O_L\).
\end{lemma}
\begin{proof}
Interleave the original steps with a computable schedule in
which each such pair \((d,c)\) occurs infinitely often. Keep
the same lower bound on the fresh unramified prime \(r\)
using the new step number. Write \(h=(d-1)/2\) and take
\[
      A(X)=r\prod_{j=1}^h(X+j),\qquad
      f(X)=X^d+2A(X)+c^d A(X)^2 .
\]
For \(r>2h+2\) the monic polynomial is Eisenstein at \(r\),
including after base change to the preceding field. It is
negative at \(-h,\ldots,-1\) and positive at zero. For
sufficiently large \(r\) it is positive at the midpoints
between consecutive negative integers in this list and at
\(-h-1/2\). Together with the negative sign at the far left
this gives \(2h+1\) distinct real roots. At a root \(z\) put
\[
             t=cz,\qquad v=1+c^d A(z).
\]
Then \(v^2=1-t^d\), with both coordinates in the required
ring. Each new \(t\) lies outside the preceding field. All
added degrees are \(P\)-numbers and the same total
ramification proof gives the same effective height cutoff.
\end{proof}

\begin{theorem}\label{th:stable142}
Let \(W\subseteq\mathbb N\) be computably enumerable and
\(g\colon\mathbb N\to\mathbb N\) computable, nondecreasing
and unbounded. There exist a field \(L\) as in
Theorem~\ref{th:units142}, an infinite recursive set
\(\Sigma\) of rational primes with
\[
  \#\{s\in\Sigma:s\le X\}\le g(\lfloor X\rfloor),\qquad
                \sum_{s\in\Sigma}s^{-\epsilon}<\infty
                          \quad(\epsilon>0),
\]
and two computable arrays of prime pairs \((m,b)\) indexed
by \(e,j\ge0\). In the first array \(b=5\), and in the
second \(b>j\). In both \(m>b+1\), \(m\notin\Sigma\).
The arrays and \(\Sigma\) may be chosen independently of \(W\).

For every number field \(F\), positive integer \(c\), finite
set \(T\) of rational primes, and every ring
\[
    \Z+c\mathcal O_L\ \subseteq A\subseteq\
                 \mathcal O_{FL}[(\Sigma\cup T)^{-1}],
\]
take \(j\ge\max(\{[F:\Q]\}\cup T)\). Use the second
array, or either array if \(5\notin T\).
For each \(e\) and each of the five equations, solubility
over \(A\) is equivalent to \(e\in W\). For all five equations this is also equivalent to Zariski density
of \(A\)-points. None of the inputs has a point over \(\Z\).

On \(\mathcal O_L\) one may always use the first array with
\(j=1\). The five decision problems on arbitrary integer
pairs \(m\ge1,b\) over \(\mathcal O_L\) are truth-table
equivalent to \(W\).
\end{theorem}
\begin{proof}
Enumerate both arrays by a computable bijection with indices
\(i\ge1\) such that \(j\le i\). Denote the corresponding
program input by \(e_i\). At step \(i\) use \(b_i=5\)
in the first array. For the second choose a prime \(b_i\)
equal to one modulo four, greater than \(i,5\) and all primes
chosen earlier. Choose a prime \(q_i\) greater than \(i,5,b_i\)
and all earlier primes. We seek a new prime \(m_i>q_i+2\)
such that
\begin{enumerate}
\item \(m_i\equiv3\bmod4\), \(m_i\equiv1\bmod b_i\),
and \(m_i\equiv-1\bmod q_h\) for \(h<i\),
\item \(v_{q_i}(m_i-1)=1\) and \(b_i\) is not a
\(q_i\)-th power modulo \(m_i\),
\item all previously selected primes of \(\Sigma\) and all
primes at most \(i\) except \(b_i\) are \(q_i\)-th powers
modulo \(m_i\).
\end{enumerate}
For the first condition the moduli are pairwise coprime.
For the other two apply the radical argument at the end
of Theorem~\ref{th:units142} with \(q=q_i\), including
\(b_i\) as one further independent radical whose action
is prescribed to be nontrivial. No previous prime of
\(\Sigma\) is five. The cyclotomic field for the first
condition has conductor prime to \(q_i\), and its degree
is prime to \(q_i\) since all prime factors of the conductor
are smaller. It is linearly disjoint from
\(\Q(\zeta_{q_i})\) over \(\Q\), and on base change to the
latter field is disjoint from the radical extension by the
coprime degrees. Thus the cyclotomic restrictions can be
imposed simultaneously by Chebotarev. Elementary prime
searches suffice to find the required \(m_i\).

Now add one prime \(s_i\) to \(\Sigma\), larger than all
previous choices, \(2^{i^2}\) and an integer \(B_i\)
with \(g(B_i)\ge i\), congruent to one modulo
\(\prod_{h\le i}m_h\). Dirichlet's theorem applies.
The increasing sequence makes membership decidable, and
the two bounds on \(\Sigma\) follow immediately. In
particular, all its members are \(q_i\)-th powers modulo
\(m_i\), including those chosen before step \(i\).

Take \(P\) to consist of every odd prime outside the
increasing sequence \((q_i)\), together with precisely
the \(q_i\) for which \(e_i\in W\). This is a computably
enumerable set containing three. Apply
Theorem~\ref{th:units142} with Lemma~\ref{lem:dense142}. Quadratic reciprocity gives
\((b_i/m_i)=1\). Thus the order of \(b_i\) modulo \(m_i\)
is odd, divisible by \(q_i\), and divisible by no other
marked prime \(q_h\). Indeed the earlier ones are excluded
by the first condition and later ones are larger than \(m_i\).
Also \(m_i\) itself is unmarked.

Suppose \(e_i\in W\). Write \(c=m_i^a c_0\) with
\((c_0,m_i)=1\). Choose \(b'\equiv b_i\bmod m_i^{a+1}\)
and \(b'\equiv1\bmod c_0\). Its order modulo \(m_i c\)
is a \(P\)-number, since lifting from \(m_i\) to its powers
only adds factors of \(m_i\). With no primes inverted,
Theorem~\ref{th:units142} gives a unit
\(\alpha\equiv b'\bmod m_i c\mathcal O_L\).
Then \((\alpha-b_i)/m_i\in\Z+c\mathcal O_L\), and
\(\alpha^{-1}\) lies there as well, by reducing an integer
inverse of \(b'\) modulo \(c\). This proves the positive
assertion even at conductors divisible by \(m_i\).

For density take a unit \(\epsilon\) of infinite order
in a totally real cubic subfield, using Dirichlet's unit
theorem. Raise it to a positive power so that
\(\epsilon\equiv1\bmod m_i c\) in that subfield's ring
of integers. Replace \(\alpha\) by \(\alpha\epsilon^h\),
\(h\ge0\). This already gives density on the conic.
For the cubics take independently \(1+Y=\epsilon^k\),
\(k\ge0\), and \(U\in\Z\) when present. With
\(p=(\alpha\epsilon^h)^{-1}\) solve for \(Z\) using the
unit \(1+Y\). On this open set \(p,1+Y,U\) are independent
coordinates, omitting \(U\) in three variables. A product
of infinite sets is Zariski dense.

For the quartics fix \(p\) as above and put
\(Z_0=(p^{-1}-b_i)/m_i\). Use
\[
            x=pt,\qquad U=pu,\qquad Z=Z_0+pv.
\]
In three variables use Lemma~\ref{lem:dense142} with \(d=3\).
In four variables take a nonzero even integer \(a\),
\(t=1+2ak\) for \(k\in\Z\), and
\(v-u=a,\ v+u=(1-t^3)/a\). The latter quotient is even,
so \(v,u\) are integers. The pairs \((a,t)\) are dense in
the indicated open chart since for each of infinitely many
\(a\) the set of \(t\)'s is infinite. Varying \(p\)
independently gives density in both cases.

Conversely a solution in the upper ring yields a solution
of the conic there by Lemma~\ref{lem:five142}. The two
coordinates belong to the corresponding localisation for
some \(FK_n\), with \(K_n\) from the construction of \(L\).
As \(m_i>i\ge j\) and \(m_i\notin\Sigma\), we can take norms
modulo \(m_i\). All primes inverted are \(q_i\)-th powers
there, by the third condition and the restriction on \(T\).
The sign is also such a power. Hence \(q_i\mid[FK_n:\Q]\).
Since \([FK_n:K_n]\le[F:\Q]<q_i\), we must have
\(q_i\mid[K_n:\Q]\). This forces \(e_i\in W\).
Over \(\Z\) neither sign can be \(b_i\bmod m_i\).
Finally the criterion for arbitrary pairs over
\(\mathcal O_L\) uses finitely many nonadaptive membership
queries to \(P\), each decidable by at most one query to \(W\).
The first array supplies the reverse reduction.
\end{proof}

\begin{example}
One possible first step in the first array takes
\(i=1,\ b_i=5,\ q_i=7,\ m_i=211\). Indeed
\(211\equiv3\bmod4\), \(211\equiv1\bmod5\),
\(210=2\cdot3\cdot5\cdot7\), and the order of five is 35
since its fifth and seventh powers are \(171,55\bmod211\)
and \(55^5\equiv1\bmod211\). For a bound allowing the
first choice this early, \(2111=10\cdot211+1\) is a
possible prime of \(\Sigma\). Here five is an unmarked
prime. Thus solubility on \(\mathcal O_L\) depends just
on whether seven is admitted to \(P\).

The single congruence \(5\bmod31\) illustrates the conductor
calculation in isolation, without requiring 31 to be a selected
input. Suppose \(3,31\in P\) and \(c=62\). We may take
\(b'=5\), since it is one modulo two. As \(5^3=1+4\cdot31\),
its order modulo \(31^2\) is \(93\). The theorem on units
gives \(\alpha=5+1922z\) for an algebraic integer \(z\).
Thus \(Z=62z\), and \(p=\alpha^{-1}\equiv25\bmod62\)
since \(5\cdot25=125\). Both coordinates lie in
\(\Z+62\mathcal O_L\), although the modulus 31 divides 62.
\end{example}

The lower ring can be the ring of all integers of \(L\) itself.
In particular this construction requires no rational prime
denominators. It changes the field, and the negative instances
over the ordinary integers include every input in the arrays.

\begin{corollary}\label{cor:genus142}
With this same field and these same inputs and rings, for
each \(P\)-number \(d\ge3\) the equation
\[
      (p(b+mZ)-1)^2=m^2p(p^d-x^d+\delta p^{d-2}U^2)
\]
has a point if and only if \(e\in W\), again equivalent to
density. Omit \(U\) when \(\delta=0\). In three variables
the smooth geometric model is a product of a torus with
an affine curve of genus \((d-1)/2\), unbounded even along
\(d=3^n\).
\end{corollary}
\begin{proof}
The same unit implication holds. Over a field replace \(mp^2\)
in the denominator defining \(v\) by \(mp^{(d+1)/2}\).
This gives \(v^2=1-t^d+\delta u^2\). For the double cover
the branch points are the \(d\) simple roots and infinity,
giving the stated genus. For density insert
\(Z=Z_0+p^{(d-1)/2}v\) and use Lemma~\ref{lem:dense142}
or the same even \(a\) with \(v+u=(1-t^d)/a\).
\end{proof}

The same answers persist if \(FL\) in the upper ring is
extended to \(GFL\) for a Galois extension \(G/\Q\)
all of whose finite Galois subfields have degrees prime
to the selected \(q_i\). For example \(G\) can be the
compositum of all finite Galois extensions of two-power
degree. Indeed a witness uses just a finite Galois
subfield \(G_0\), and \([G_0FK_n:FK_n]\) divides
\([G_0:\Q]\). This gives exactly the same norm obstruction.
No height cutoff for \(GFL\) is asserted.

\section[All algebraic fields]{A common localisation with an exact degree criterion}
\label{sec:ray142}

We change the quantifiers. This time the field can be any
algebraic extension of \(\Q\). The localisation will depend on
the set being represented. For an algebraic field \(E/\Q\)
write \(d\mid[E:\Q]_{\rm st}\) if a finite subfield of \(E\)
has degree divisible by \(d\). These are the finite divisors
of its supernatural degree. Divisibility by each member of
a finite list implies divisibility by their least common multiple,
by taking the compositum.

\begin{theorem}\label{th:ray142}
Let \(W\subseteq\mathbb N\) be computably enumerable, let
\((k_i)_{i\ge0}\) be any computable sequence of integers
at least two and let \(g\) be as in Theorem~\ref{th:stable142}.
There are a recursive set \(\Lambda\) of rational primes
with the two bounds of that theorem and a computable increasing
sequence of primes \(l_i>37\) outside \(\Lambda\).
For every algebraic extension \(E/\Q\), every ring
\[
       \Z[\Lambda^{-1}]\subseteq A
                    \subseteq\mathcal O_E[\Lambda^{-1}],
       \qquad \operatorname{Frac}(A)=E ,
\]
and every \(i\), each of the five equations with \(m=l_i,b=5\)
is soluble over \(A\) exactly when
\[
                  i\in W\qquad\text{or}\qquad k_i\mid[E:\Q]_{\rm st}.
\]
For the conic and the cubics this is again equivalent to
Zariski density. In particular, at a negative index every
number field of degree divisible by \(k_i\) supplies solutions
over its localised ring of integers, and no other number
field does.
\end{theorem}

\begin{proof}
We first give two prime selection arguments.

\paragraph{An obstruction of any prescribed order.}
Given \(k\ge2\) and finitely many earlier primes \(s\ne5\),
we need arbitrarily large primes \(l\equiv1\bmod 4k\) at
which the earlier primes are \(2k\)-th powers and the
class of five modulo \(2k\)-th powers has exact order \(k\).
Using \(2k\) in this test is important when the cyclotomic
field already contains \(\sqrt5\).

Take \(B=\Q(\zeta_{20k})\), and adjoin the positive
\(2k\)-th roots of five and the earlier primes.
Write \(G\) for the Galois group over \(B\). It acts
by multiplication by \(2k\)-th roots of unity on these
radicals. We claim its image contains the vector
\((\zeta_{2k}^2,1,\ldots,1)\), in the order just given.
Indeed any character trivial on the image gives integers
\(a,a_s\) for which the positive real root
\[
                      (5^a\textstyle\prod_s s^{a_s})^{1/(2k)}
\]
belongs to \(B\). Its field over \(\Q\) is real and
Galois, since \(B/\Q\) is abelian. Its conjugates are
real roots of the same binomial and differ at most by
sign. Its square is rational. The valuation at five then
gives \(k\mid a\), so the character is trivial on the
claimed vector. Characters of a finite abelian group
separate cosets, proving the claim.

The extension obtained is Galois over \(\Q\).
Chebotarev~\cite{LO126} supplies rational primes with
Frobenius in this conjugacy class. They split in \(B\).
Conjugation raises the indicated multipliers to a common
power prime to \(2k\), leaving their orders unchanged.
At an unramified prime away from the radicands and \(20k\),
the multiplier on a radical of \(a\) reduces to
\(a^{(l-1)/(2k)}\). The kernel of this power map on
\(\F_l^\times\) consists precisely of the \(2k\)-th powers.
This proves existence, and the desired properties can
be tested without using a bound for Chebotarev.

\paragraph{Units with a specified residue.}
Let \(K\) be a number field and \(a\in\Z\) positive
and coprime to a positive integer \(D\). There are totally
positive \(\alpha\in\mathcal O_K\) with
\(\alpha\equiv a\bmod D\mathcal O_K\) whose norms are
arbitrarily large rational primes. Indeed take a degree-one
prime ideal in the narrow ray class of \((a)\) for modulus
\(D\mathcal O_K\) and all real places. The ray class field
theorem and Chebotarev give positive density in this class
\cite{Ray142,LO126}, while primes of residue degree greater
than one have density zero, as their reciprocal norms have
convergent sum. The prime ideal equals \((a)(\gamma)\)
for a totally positive \(\gamma\equiv1\) at the finite
part of the modulus. Then \(\alpha=a\gamma\) is integral
and satisfies the required conditions. Its norm is positive
also when there are no real places. One may simply enumerate
integral elements and test the congruence, positivity and norm.

\paragraph{Scheduling the conditions.}
At stage \(n=i+1\) choose \(l_i\) by the first argument
for \(k=k_i\), above 37 and all previously chosen primes,
using all primes already in \(\Lambda\). There are two
types of requests for adding primes.
\begin{enumerate}
\item When \(i\) enters \(W\), request a rational prime
congruent to five modulo \(l_i\) and one modulo all other
input primes selected by the time of service.
\item For each triple \((i,K,c)\), with \(K\) any number
field of degree divisible by \(k_i\) and \(c\ge1\), request
the norm of an element \(\alpha\in\mathcal O_K\) as follows.
Write \(c=l_i^u c_0\), \((c_0,l_i)=1\). Require
\[
       \alpha\equiv5\bmod l_i^{u+1},\qquad
       \alpha\equiv1\bmod c_0,\qquad
       \alpha\equiv1\bmod l_j\quad(j\ne i)
\]
for all other input primes selected by the time of service.
The congruences are in \(\mathcal O_K\).
\end{enumerate}
Only serve requests once their own \(l_i\) is known. A
dovetailed enumeration of the triples by monic irreducible
defining polynomials and a first-in first-out queue of
eligible requests suffice. Add at most one prime per
stage. Require the new prime to exceed all primes so far,
\(2^{n^2}\), and a threshold at which \(g\) reaches \(n\).
All finite congruences in the second request specify a single
invertible rational class by the Chinese remainder theorem.
The second selection argument therefore applies. The first
request uses just Dirichlet's theorem. Neither choice requires
recognising negative inputs. The lower bounds give both
sparsity statements, and to decide membership up to \(X\)
it suffices to run through the stages with \(2^{n^2}\le X\).
There are infinitely many requests, for instance from
fields of degree \(k_0\) and arbitrary \(c\).

Suppose \(i\notin W\). Every prime added to \(\Lambda\)
is a \(2k_i\)-th power modulo \(l_i\). This holds for the
previous ones by construction, for later requests for
other indices by their residue one, and for the norm
requests for \(i\) by the residue \(5^{[K:\Q]}\).
The sign also is such a power. A solution in the upper
ring gives a conic solution there by Lemma~\ref{lem:five142}
and hence in the localisation of a finite subfield.
Taking the norm of \(5+l_iZ\) shows that the degree
of that subfield is divisible by \(k_i\).

If \(i\in W\), use \(\alpha=s\), the prime assigned by
the first request. Then \(p=1/s,\ Z=(s-5)/l_i\)
lie in the lower ring. In the other positive case take
a finite subfield \(K\subseteq E\) of degree divisible
by \(k_i\). Some \(c\ge1\) satisfies \(c\mathcal O_K\subseteq A\).
Indeed write each integral basis element as \(x/y\) with
\(x,y\in A\), \(y\ne0\). An integral polynomial relation
for \(y\) with nonzero constant coefficient \(a\) gives
\(a/y\in\Z[y]\), so multiplying by the product of such
constants suffices. Apply the request for \((i,K,c)\),
transporting the witness through the field isomorphism
if necessary. Its congruences give
\[
         Z=(\alpha-5)/l_i\in\Z+c\mathcal O_K,\qquad
         \alpha\in A .
\]
Since \(N_{K/\Q}(\alpha)\) is inverted, the characteristic
polynomial gives \(\alpha^{-1}\in A\). This proves
sufficiency for arbitrary intermediate rings. For density,
use powers of any \(s^{l_i-1}\), \(s\in\Lambda\), in place
of \(\epsilon\) in the proof of Theorem~\ref{th:stable142}.
\end{proof}

\begin{example}
For a sample quadratic norm request take \(k_i=2,\ l_i=41\)
and \(c=2\) with no other congruences. We have
\(5^{10}\equiv-1\bmod41\), so five has order two modulo
fourth powers. In \(K=\Q(\sqrt2)\) the totally positive
element \(333+82\sqrt2\) has norm
\(333^2-2\cdot82^2=97441\), a prime. Its residue modulo
41 is five, and \(Z=8+2\sqrt2\) belongs to the indicated
order. Inverting the norm gives a solution in that order
after localisation. The norm is \(25\bmod41\), a fourth
power, so it does not remove the rational obstruction.

At a negative index with \(k_i=6\), the criterion is
satisfied in every sextic field. It also holds in an
algebraic field containing a quadratic and a cubic subfield,
by their compositum. A union of nested fields of degrees
\(2^n\) fails the criterion at every finite stage and hence
in the union.
\end{example}

\begin{corollary}\label{cor:tail142}
There is one recursive support as sparse as above on which
all five solubility problems are undecidable simultaneously
over every indicated ring whose fraction field has a
supernatural degree missing some positive integer divisor.
On fields with every finite divisor, all the selected
inputs for this construction are positive.
\end{corollary}
\begin{proof}
Use \(k_i=(i+2)!\) and a nonrecursive enumerable \(W\).
If a finite divisor is missing, all sufficiently large indices
have exactly the answer given by \(W\), so the answer set
cannot be recursive. This is a statement for each field,
without a uniform algorithm to find the finite cutoff.
The last assertion follows directly from the criterion.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}